\documentclass[11pt,a4paper]{article}

\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\DeclareFontFamily{OMX}{cmex}{}
\DeclareFontShape{OMX}{cmex}{m}{n}{<->cmex10}{}
\usepackage[margin=25.8mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,allcolors=teal]{hyperref}
\definecolor{ink}{HTML}{133D54}
\newtheorem{thm}{Theorem}[section]

\theoremstyle{remark}

\theoremstyle{plain}
\newtheorem{theorem}[thm]{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{corollary}[thm]{Corollary}
\title{Optimal Covers for the Integral Artin Determinant Kernel in Iwasawa Theory}
\author{Requirebuzz}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}
\begin{abstract}
For a prescribed profinite source we determine the smallest finite
kernel needed to annihilate the transition on the integral kernel of
all Artin determinants. The optimum is central and makes the entire
kernel upstairs vanish. Over number fields we give a local computation
outside the exceptional dyadic range. For abelian kernels in virtually
abelian covers we prove a sharp tradeoff between torsion and dimension.
On one family of Galois towers a cyclic defect of order $p^b$ costs
$p^b-1$ torsion-free dimensions under virtual abelianness and one
dimension if a central extension is allowed to leave that class.
For a second family no central lattice extension suffices. Over a fixed lower tower the optimal finite degree can grow without bound as the allowed upper tower varies.
These are statements about integral $K_1$ and, in the torsion-free
case, its image at the canonical localization.
\end{abstract}
\section{Optimal central extensions over a prescribed tower}
\label{sec:arith}
Here the coefficients in the Iwasawa algebra are $\mathbf Z_p$.
All group cochains are continuous, all subgroups used as kernels are
closed, and derived groups mean closed derived groups.
Put $\Delta=\mathbf Q_p/\mathbf Z_p$ with trivial action and
$\Delta_j=\Delta[p^j]$. For a finitely generated pro-$p$ group $P$
let $\mathcal D(P)$ denote the kernel in $K_1(\mathbf Z_p[[P]])$
of all finite-image Artin determinants. Write
\[
 C(P)=\{[a]\in H^2(P,\Delta):
        a(x,y)=a(y,x)\text{ whenever }xy=yx\}.
\]
This is the group of classes preserving commuting pairs. A central
extension is called CP if lifts of every commuting pair commute.
Changing a cocycle by a coboundary preserves the displayed condition.

\begin{lemma}\label{arith:cp}
There is a natural identification $\mathcal D(P)^\vee=C(P)$.
If $E\to P$ is a central CP extension with finite $p$-kernel,
then inflation $C(P)\to C(E)$ is onto.
\end{lemma}
\begin{proof}
We take the finite $p$-group identification and $K_1$ continuity
from the inputs to c3ed, Theorem 3.1, with coefficients $\mathbf Z_p$.
Those inputs require only finite generation of an open pro-$p$
subgroup for the adic step. At finite level the dual of the Schur
multiplier modulo images from abelian subgroups is the subgroup
of $H^2(-,\Delta)$ split on abelian subgroups, since $\Delta$
is divisible. It is exactly the group above, since an abelian
extension by a divisible group splits. Dualizing the inverse
limit of finite kernels gives the direct limit of the duals.
A continuous cocycle factors through a finite quotient. If it is
symmetric on commuting pairs, the commutators of pairs where it
is asymmetric form a compact set avoiding the identity. Refining
the quotient to avoid this set in its kernel gives the CP property
at finite level. Coboundaries descend after refinement as well.

For surjectivity, represent a class in $C(E)$ by a central
extension by $\Delta$. The preimage of $A=\ker(E\to P)$ is central
by the CP property on $E$. Split it over the finite abelian group
$A$ by divisibility and quotient by the resulting copy of $A$.
The quotient is a CP extension of $P$, since commuting pairs there
lift to commuting pairs in $E$. Its pullback recovers the given
extension. Continuous sections here exist since a finite normal kernel
in a profinite group is avoided by some open normal subgroup, so
cosets give a continuous set section. Composing such a section of
$E\to P$ with the initial cocycle section and the quotient suffices.
\end{proof}

\subsection{The exact minimum}
Fix any continuous epimorphism $\pi:\Gamma\to G$ from a profinite
group to a finitely generated pro-$p$ group with $B=\mathcal D(G)$
finite. Write $C=C(G)=B^\vee$, $r=\dim_{\mathbf F_p}C/pC$.
Consider all factorizations $\Gamma\twoheadrightarrow E
\twoheadrightarrow G$ with finite $p$-kernel $A=\ker(E\to G)$.
They need not be central. Then $E$ is again finitely generated
pro-$p$. We ask that $\mathcal D(E)\to B$ be zero. Define
\begin{align*}
 I_j&=\operatorname{im}\left(
 \ker\big(H^2(G,\Delta_j)\to H^2(\Gamma,\Delta_j)\big)
 \longrightarrow H^2(G,\Delta)\right),\\
 U_j&=\big((C\cap I_j)+pC\big)/pC,\qquad
 d_j=\dim_{\mathbf F_p} U_j \qquad (j\ge 0).
\end{align*}
This is an increasing filtration with $d_0=0$. Both cohomology
maps inside the kernel and its target use the \emph{same}
finite coefficient group.

\begin{theorem}[Optimal finite kernel]\label{arith:optimal}
Such a factorization exists precisely when
$\operatorname{inf}_\pi C=0$ in $H^2(\Gamma,\Delta)$, equivalently
$d_j=r$ for some $j$. In that case put
\[
 A_{\min}=\bigoplus_{j\ge1}(\mathbf Z/p^j)^{d_j-d_{j-1}} .
\]
Every qualifying kernel $A$ has $A_{\min}$ as a quotient,
even if $A$ is nonabelian. There is a central CP factorization
attaining $A=A_{\min}$, with
\[
 \mathcal D(E)=0,\qquad A\cap E'\simeq B.
\]
In particular the minimum degree, exponent and number of generators
are attained simultaneously and equal
\[
 p^{\sum_{j\ge0}(r-d_j)},\qquad p^{\min\{j:d_j=r\}},\qquad r .
\]
Among kernels of minimum degree the isomorphism type is forced.
For $B=0$ take the identity extension.
\end{theorem}
\begin{proof}
For a finite kernel as above, invariant characters
$\lambda:A\to\Delta$ have a transgression
$\tau\lambda\in H^2(G,\Delta)$ obtained by applying $\lambda$
to the factor set of a continuous section. Its kernel consists
of restrictions of characters of $E$, and its image is the kernel
of inflation from $G$ to $E$. Indeed, if the inflated normalized
cocycle is $db$ with $b(1)=0$, then
$b(ax)=b(xa)=b(a)+b(x)$ for $a\in A$, $x\in E$. Thus
$b|_A$ is an invariant character. Evaluating on section elements
identifies the original class with $\pm\tau(b|_A)$.
Conversely the section gives such a cochain for each transgression,
and a coboundary on $G$ lets us correct the cochain to a character
on $E$. The argument works unchanged with $\Delta_j$.

The required map is zero just when inflation kills $C$, by
Lemma~\ref{arith:cp}. Necessarily $\operatorname{inf}_\pi C=0$.
The union of the $I_j$ is the kernel of this latter inflation,
since cocycles and cochains trivializing them have finite images.
A subgroup surjecting onto $C/pC$ equals $C$, by iterating
multiplication by $p$. This proves the equivalence with
$d_j=r$ eventually.

Given any qualifying factorization, let
$X=\tau^{-1}(C)\subseteq (A/[E,A])^\vee$.
Then $X\to C$ is onto, and $\tau(X[p^j])\subseteq I_j$
by the finite-coefficient argument. Thus $X/X[p^j]$ surjects
onto $(C/pC)/U_j$. Consequently $X$ has at least $r-d_j$
cyclic factors of order greater than $p^j$ for every $j$.
Ordering elementary divisors shows that $A_{\min}$ embeds in
$X$. Dualizing exhibits it as a quotient of $A/[E,A]$, proving
also the generator bound.

Choose a basis of $C/pC$ adapted to the $U_j$. Lift each basis
element first appearing at $j$ to a class in $C\cap I_j$ and
then to a normalized $\Delta_j$-valued cocycle $a_i$ on $G$ with
$\pi^*a_i=db_i$ for a $\Delta_j$-valued cochain on $\Gamma$.
With $N=\ker\pi$, the restrictions $b_i|_N$ are invariant
characters by the same calculation. Divide $\Gamma$ by their
joint kernel inside $N$. The resulting kernel over $G$ is central
and embeds in $A_{\min}$. All the $b_i$ descend, so inflation
kills $C$ and the lower bound forces equality.

In this optimal construction the coordinate characters generate
$A^\vee$, and their transgressions generate exactly $C$.
The cocycles $a_i$ are symmetric on commuting pairs because
$\Delta_j\hookrightarrow\Delta$ is injective. Equivalently, each
coordinate character kills the commutator of any lifts of such a
pair. This proves the CP property. Lemma~\ref{arith:cp} now gives
$C(E)=0$. The characters of $A$ extending to $E$ are exactly those
vanishing on $A\cap E'$, since characters of a finite subgroup of
$E^{\rm ab}$ extend after choosing a finite quotient injective on
that subgroup. Hence $(A\cap E')^\vee\simeq C$, as claimed.
\end{proof}

The calculation distinguishes two costs. Even without a specified
$\Gamma$, killing $\mathcal D(G)$ requires kernel order at least
$|B|$ by transgression. For a specified $\Gamma$, equality is
equivalent to the following test. For cyclic direct-summand generators
$c_i$ of $C$ of orders $p^{n_i}$, each $c_i$ must belong to $I_{n_i}$.
Indeed such lifts suffice by the construction. Conversely a kernel
of order $|B|$ gives an isomorphism $A^\vee\to C$ by transgression,
with $A$ central by the lower bound. This also proves independence
of the chosen decomposition.

\begin{corollary}[A fixed source]\label{arith:fixed}
Suppose $\operatorname{inf}_\pi C=0$ and $\Gamma$ is finitely
generated pro-$p$. For $T=\ker(\Gamma^{\rm ab}\to G^{\rm ab})$,
\[
 |B|\ \mid\ |A_{\min}|\ \mid\ |B|\cdot|\operatorname{tors}T|.
\]
In particular if $\Gamma^{\rm ab}$ is torsion-free, the optimal
kernel is isomorphic to $B$.
\end{corollary}
\begin{proof}
In $\operatorname{Hom}(N,\Delta)^\Gamma$, take the subgroup $X$
generated by the restrictions of cochains trivializing generators
of $C$ and all restrictions of characters of $\Gamma$.
The preceding cochain argument gives an exact sequence
\[
 0\longrightarrow T^\vee\longrightarrow X\longrightarrow C
 \longrightarrow 0 .
\]
Indeed a combination with trivial class can be corrected by an
inflated cochain to a character, and characters of $T$ extend to
$\Gamma^{\rm ab}$ by finite quotients and divisibility.
The divisible summand of $T^\vee$ splits off in $X$ as well.
A finite complement of order $|C|\cdot|\operatorname{tors}T|$
therefore maps onto $C$. Its joint annihilator in $N$ gives a
central factorization killing $C$, proving the bound.
\end{proof}

\subsection{Number fields and real places}
\begin{corollary}\label{arith:absolute}
Let $F_\infty/F$ be a Galois extension of a number field with
$G$ as above. For $\Gamma=\Gamma_F$, the absolute Galois group,
an optimal extension $E$ always exists. Every real place split
in $F_\infty$ may be required to remain split, without changing
any minimum. If the original tower is finitely ramified, so
is the enlarged tower.
\end{corollary}
\begin{proof}
Use Tate's vanishing $H^2(\Gamma_F,\mathbf Q/\mathbf Z)=0$,
as in Patrikis, Corollary 3.9, for an arbitrary number field,
and take the direct summand $\Delta$. At a split real place
each $b_i$ in Theorem~\ref{arith:optimal} restricts to a character
of a group of order two. For $p=2$ subtract a quadratic character
with those restrictions at all the specified places, viewed in
$\Delta_j$. Such a character comes from a square root of an
element of $F$ with the required signs by weak approximation.
For odd $p$ all these restrictions already vanish. This produces
the same upper bound, with the same unrestricted lower bound.
Each corrected $b_i$ factors as a function through a finite Galois
quotient. The new field lies in the compositum of the original
tower and finitely many number fields.
\end{proof}

\subsection{A bound independent of the number of cyclic factors}
Suppose $p$ is odd, or $p=2$ and $\sqrt{-1}\in F$.
Take a finite set $S$ of finite places of $F$ containing the
ramified finite places of $F_\infty/F$ and all places over $p$.
Define
\[
 W_S=\left(\prod_{v\in S}\mu_{p^\infty}(F_v)\right)
             \big/\mu_{p^\infty}(F)_{\rm diag}.
\]
The set $S$ in this statement concerns the \emph{original} tower.
Auxiliary ramification is allowed in the enlarged tower.

For use in the bound, replace $W_S$ above by the smaller group
\[
 W_S^0=H_S/M,\qquad
 P_S=\prod_{v\in S}\mu_{p^\infty}(F_v),\quad
 H_S=\ker(P_S\xrightarrow{\ \rho_S\ }G^{\rm ab}),\quad
 M=\mu_{p^\infty}(F)_{\rm diag}.
\]
Here $\rho_S$ is the product of the local reciprocity maps followed by
projection. The diagonal is in its kernel by global reciprocity, since
the original tower is unramified outside $S$ and there are no archimedean
$p$-characters in these cases. Use additive notation for these groups.
The group $H_S$ may be recovered from one sufficiently fine finite
quotient of $G^{\rm ab}$ since $P_S$ is finite.

\begin{theorem}[Finite local computation and bound]\label{arith:local}
For $c\in C[p^j]$ take a normalized cocycle $a$ on $G$ lifting it to
$\Delta_j$, and on each $\Gamma_{F_v}$ for $v\in S$ choose a continuous
$\Delta$-valued $b_v$ with $db_v=\pi_v^*a$. Write $\pi_v$ for the local
map to $G$. Regard $p^j b_v$ as a character by local reciprocity. Then
\[
 \begin{split}
 \lambda_j(c)(z)&=\sum_{v\in S}(p^jb_v)(z_v),\qquad z\in H_S[p^j],\\
 C\cap I_j&=\ker\!\left(\lambda_j:C[p^j]\to H_S[p^j]^\vee\right).
 \end{split}
\]
The maps are independent of choices and kill $M[p^j]$ on the argument
side. Thus Theorem~\ref{arith:optimal} uses finite local pairings.
For the optimal extension over $\Gamma_F$,
\[
 |B|\ \mid\ |A_{\min}|\ \mid\ |B|\cdot|W_S^0|.
\]
More precisely, $A_{\min}$ is a quotient of an abelian group
fitting into $0\to B\to A_0\to W_0\to0$ for a quotient $W_0$
of $W_S^0$. In particular $W_S^0=0$ forces $A_{\min}\simeq B$.
It suffices to use $j$ through
$\log_p\exp B+\log_p\exp W_S^0$ when $B\ne0$.
\end{theorem}
\begin{proof}
Write $Y=\operatorname{Hom}(\Gamma_F,\Delta)$ and
$Y_v=\operatorname{Hom}(\Gamma_{F_v},\Delta)$. Use reciprocity
to regard these characters as characters of the idele class group
and the local multiplicative groups respectively. We need two
consequences of Grunwald--Wang in the proof.
\begin{enumerate}
\item Characters of order dividing $p^t$ prescribed at finitely
many places can simultaneously be realized by a global character
of order dividing $p^t$.
\item An element of $Y$ locally divisible by $p^t$ everywhere is
divisible by $p^t$ in $Y$.
\end{enumerate}
For (1) use Wang, Theorem 2.2. For (2) let $m=p^t$.
The obstruction is dual to the kernel of
$F^\times/F^{\times m}\to\prod_v F_v^\times/F_v^{\times m}$
by Conrad, \S3, (3.1) and the argument following it. This kernel
vanishes by Wang, Proposition 2.1. A root of a character of finite
$p$-power order again has finite $p$-power order. The exceptional
case in both results requires $8\mid m$ and $-1$ nonsquare in $F$,
excluded here. At a finite place the pro-$p$ completion of
$F_v^\times$ is a product of a free finite-rank $\mathbf Z_p$-module
and $\mu_{p^\infty}(F_v)$, by the valuation and the logarithm on
deep principal units. Thus characters on this torsion subgroup
extend locally with the same order bound, and characters trivial
there are infinitely $p$-divisible. Infinite places contribute
no $p$-characters under our hypotheses.

A lift $a$ exists by the coefficient sequence for multiplication
by $p^j$ on $\Delta$. By Tate vanishing we may take the $b_v$ to be
restrictions of one global primitive $b$ with $db=\pi^*a$, and put
$y=p^j b\in Y$. Any other local choice changes the local character
by a $p^j$-multiple, zero on $P_S[p^j]$. A change of the lifting
cocycle has the form $a'=a+df$ with $f$ valued in $\Delta$,
$p^jf$ a character of $G$. Thus the change of evaluation on
$P_S[p^j]$ factors through $\rho_S$. This proves independence
and additivity, and gives zero if a lift already has a $\Delta_j$-valued
primitive on $\Gamma_F$. For a place outside $S$ the local inflation
factors through $\widehat{\mathbf Z}$, so it has a $\Delta_j$-valued
primitive there, by lifting a generator in the finite-kernel extension
of the procyclic group. Hence $y$ is locally $p^j$-divisible outside
$S$. Reciprocity now gives vanishing on $M[p^j]$.

Conversely, suppose $\lambda_j(c)=0$. The restriction of $y$ to
$P_S[p^j]$ factors through the finite subgroup $\rho_S(P_S[p^j])$ of
$G^{\rm ab}$. Extend that character to $G^{\rm ab}$ by finite approximation
and divisibility, calling the extension $\chi$. Take a continuous
cochain $f$ on $G$ with $p^jf=\chi$, choosing roots on the finite image.
Replace $a$ by $a-df$ and $b$ by $b-\pi^*f$. The new $p^j b$ is locally
$p^j$-divisible everywhere, since it kills all local $p^j$-torsion
at $S$ and the change is unramified elsewhere. By (2) subtract a
global character from $b$ to obtain a $\Delta_j$-valued primitive.
This proves the formula.

We next bound the total degree, retaining the dependence among the
different exponents. Let $N=\ker(\Gamma_F\to G)$.

Choose cyclic summand generators $c_i$ of $C$ of orders $p^{n_i}$.
Choose normalized cocycles $a_i$ representing them with values in
$\Delta_{n_i}$ by the coefficient sequence for multiplication by
$p^{n_i}$ on $\Delta$. Take cochains $b_i$ on $\Gamma_F$ with
$db_i=\pi^*a_i$ as in Corollary~\ref{arith:absolute}, now
$\Delta$-valued, and put $y_i=p^{n_i}b_i\in Y$.
At $v\notin S$ finite, $\pi$ factors locally through the unramified
quotient $\widehat{\mathbf Z}$. The inflated cocycle there has a
$\Delta_{n_i}$-valued primitive. Indeed a central extension of
$\widehat{\mathbf Z}$ by this finite group splits by lifting a
topological generator. Subtracting this primitive from the local
$b_i$ proves
\[
 y_i|_v\in p^{n_i}Y_v\qquad(v\notin S).
\]
Consequently the sum of the restrictions of $y_i$ at $S$ on the
diagonal group $M=\mu_{p^\infty}(F)$ vanishes on $M[p^{n_i}]$,
by reciprocity on principal ideles. This sum is divisible by
$p^{n_i}$ in $M^\vee$ since $M$ is cyclic. Extend a negative
$p^{n_i}$-division of the sum from $M$ to the torsion group at one
place of $S$, then to a local character. Prescribe zero at the
other places of $S$ and use (1) to add a global character to
$b_i$. We can therefore assume $y_i\in Y^\circ$, where $Y^\circ$
consists of characters whose sum at $S$ vanishes on $M$.
The divisibility outside $S$ persists.

Form the discrete abelian group
\[
 X_0=\left(Y^\circ\oplus\bigoplus_i\mathbf Z x_i\right)
       \big/\langle p^{n_i}x_i-y_i\rangle_i.
\]
It is an extension of $C$ by $Y^\circ$, mapping $x_i$ to $c_i$.
There is a map $X_0\to\operatorname{Hom}(N,\Delta)^{\Gamma_F}$
by restriction and $x_i\mapsto b_i|_N$. Also, for each $v\notin S$
there is a map $X_0\to Y_v$ extending restriction by the local
divisibility above. Let $Y_G\subseteq Y^\circ$ be the inflated character group of $G$.
In $X_0/Y_G$ take a finite subgroup $X$ of least order mapping onto
$C$. One exists since the $x_i$ have finite order.
Write $K'=X\cap(Y^\circ/Y_G)$. Minimality gives $K'\subseteq pX$.
Indeed a nonzero vector in the kernel modulo $p$ represented by an
element of $K'$ could be completed to a basis and omitted, still
generating the image modulo $p$.

Restriction gives a map $K'\to(W_S^0)^\vee$. To prove injectivity,
suppose its kernel contains a nonzero element $y$ of order $p$. Write
$y\in p^t X\setminus p^{t+1}X$, $t\ge1$. Then $y=p^t z$ for a cyclic
direct-summand generator $z$ of order $p^{t+1}$. In fact the nonzero
coordinates of $y$ are order-$p$ elements in factors of length at
least $t+1$, one of length exactly $t+1$. Divide each by $p^t$ in its
factor choosing order $p^{t+1}$. The coordinate of exact length is
a generator, giving the direct summand.

Choose a representative $\widetilde y$ in $Y^\circ$. Since it vanishes
on $H_S$, subtract a character of $Y_G$ extending its values on
$\rho_S(P_S)$, making it zero on all torsion at $S$. Outside $S$
the identity $y=p^t z$ lifted to $X_0$ is valid up to an element
of $Y_G$. Apply the maps $X_0\to Y_v$ there. Every element of $Y_G$
is unramified at these places and thus locally $p^t$-divisible.
It follows from (2) that $\widetilde y=p^t y_0$ in $Y$.
The restrictions of $y_0$ to local torsion at $S$ have order dividing
$p^t$. Extend them locally and use (1) to subtract a global character
killed by $p^t$, giving $y_0\in Y^\circ$. Replacing $z$ by $z-[y_0]$
preserves its image in $C$ and reduces its order by a factor of at least
$p$. Keeping a complement unchanged contradicts minimality.

Dualizing $X$ gives $A_0$ with $W_0=(K')^\vee$. The map on $N$
annihilates $Y_G$, and the image of $X$ has transgression image $C$
up to sign. Its joint annihilator gives a central extension qualifying
in Theorem~\ref{arith:optimal}, with kernel a quotient of $A_0$.
That theorem makes $A_{\min}$ a quotient of this kernel. The exponent
of $A_0$ divides $\exp B\cdot\exp W_S^0$, proving the cutoff.
\end{proof}
\paragraph{Scope and sources.}
The abstract finite CP cover and its trivial Bogomolov multiplier
are already in U.~Je\v zernik and P.~Moravec,
\url{https://arxiv.org/abs/1510.01536v1}, Theorems 4.2 and 4.5.
M.~Witte,
\emph{Non-Commutative $L$-Functions for $p$-Adic Representations
over Totally Real Fields}, Doc.\ Math.\ 24 (2019), Corollary 2.4
(\url{https://ems.press/content/serial-article-files/26488?nt=1}),
obtains a finite $p$-power enlargement killing the transition over
a finite extension of a $\mathbf Z_p$-extension, preserving prescribed
split real places. Our prescribed-source filtration optimizes all
elementary divisors and gives vanishing upstairs in the pro-$p$
case with finite $B$. The resulting group may have $p$-torsion.
These assertions are integral. They do not identify the image of
$B$ in the classical quotient algebra.

The arithmetic existence input is S.~Patrikis,
\emph{Generalized Kuga--Satake theory and good reduction properties
of Galois representations}, Corollary 3.9,
\url{https://msp.org/ant/2017/11-10/ant-v11-n10-p06-s.pdf}.
The local bound additionally uses the character form of local
and global class field theory as in B.~Conrad,
\emph{Lifting global representations with local properties}, \S3,
especially (3.1),
\url{https://virtualmath1.stanford.edu/~conrad/papers/locchar.pdf},
and S.~Wang, \url{https://arxiv.org/abs/1401.0389v1},
Proposition 2.1 and Theorem 2.2. These arithmetic inputs are
unnecessary for Theorem~\ref{arith:optimal} and
Corollary~\ref{arith:fixed}.

\section{The dimension required to remove the ambiguity}
A cover means a continuous epimorphism $E\to G$ of compact $p$-adic
Lie pro-$p$ groups. Call the condition that the induced map
$\mathcal D(E)\to\mathcal D(G)$ is zero (Z). For abelian kernels,
dimension means $\mathbf Z_p$-rank.

For $B=\bigoplus_{i=1}^s\mathbf Z/p^{b_i}$ with $b_i>0$ put
\[
 F_B(h)=\min\left\{\sum_i(p^{c_i}-1):
 0\le c_i\le b_i,\ c_i\in\mathbf Z,\ \sum_i(b_i-c_i)\le h\right\}.
\]
One can decrease a largest positive exponent at each step. The savings
for a factor of height $k$ start at $(p-1)p^{k-1}$ and decrease
geometrically, so this selects the largest savings overall.

\begin{theorem}[Sharp rank and torsion bounds]\label{cost}
Let $h$ be a nonnegative integer.
\begin{enumerate}
\item If $\mathcal D(G)\simeq B$ and a cover satisfying (Z) is virtually
abelian with abelian kernel $N$ of torsion order at most $p^h$, then
\[
 \dim N-\dim N^E\ \ge\ F_B(h).
\]
For a torsion-free abelian kernel, without virtual abelianness of the cover,
one always has $\dim N\ge s$.
\item For every $B$ there is a single torsion-free metabelian
virtually abelian $G$ with $\mathcal D(G)\simeq B$ attaining the first
minimum for every $h$, with $\dim N=F_B(h)$ and $\mathcal D(E)=0$.
There is also a central cover of this same $G$ with
$N=\mathbf Z_p^s$ and $\mathcal D(E)=0$.
\item These minima hold over the same Galois tower. For any $p^u\ge
3s+2$ take the degree-$p^u$ layer of the cyclotomic $\mathbf Z_p$-extension
of $\mathbf Q(i)$ as base. One may require the tower and all indicated
extensions to contain the cyclotomic direction and to be unramified away
from $p$ at finite places.
\end{enumerate}
\end{theorem}
Thus a cyclic ambiguity of order $p^b$ can cost exactly
$p^b-1$ dimensions in a torsion-free virtually abelian cover with
abelian kernel and just one dimension in a torsion-free central extension.
The lower bounds concern arbitrary covering maps of the specified type.

\subsection{Lower bound}
Put $N_{\rm co}=N/\overline{[E,N]}$. By Lemma~\ref{arith:cp}, (Z) means
inflation kills $C(G)$. The transgression argument of
Theorem~\ref{arith:optimal} works for an infinite kernel as well. A primitive of an inflated normalized cocycle restricts to an invariant
character, and two primitives with equal restriction differ by a cochain
from $G$. More precisely for two cocycles the difference of their
primitives descends whenever their restrictions agree, using the coset
identity there. Thus $B^\vee$ is a subquotient of $N_{\rm co}^\vee$,
and restrictions of characters of $E$ contribute zero. For
$N=\mathbf Z_p^r$ any such finite subquotient needs at most $r$ generators,
by lifting generators to a finite subgroup of $N_{\rm co}^\vee\subseteq\Delta^r$.

Suppose $E$ is virtually abelian. Its closed derived group has finite
intersection with its centre. Indeed take an open normal abelian lattice
$U$. Transfer to $U$ is a homomorphism and sends $z\in U\cap Z(E)$ to
$z^{[E:U]}$, which is injective there (multiply the coset factors,
which telescope under composition). This also works for quotients of $E$
by taking high powers of the image of $U$. Hence $N_{\rm co}\to E^{\rm ab}$
has finite kernel $J$, since $N_{\rm co}$ is central in
$E/\overline{[E,N]}$. Every character of $N_{\rm co}$ killing $J$
extends across $E^{\rm ab}$ by finite approximation and divisibility.
Thus $B$ is a subquotient of $\operatorname{tors} N_{\rm co}$.

Set $X=N/N_{\rm tors}$ for abelian $N$. Its action factors through a finite
$p$-group $P$, since an open abelian normal subgroup centralizes an open
subgroup of $N$, hence acts trivially on $X$. The kernel of
$\operatorname{tors}N_{\rm co}\to\operatorname{tors}X_P$ has order
at most $p^h$. Consequently a quotient $B'$ of $B$ by a subgroup of
order at most $p^h$ is a subquotient of $\operatorname{tors}X_P$.
Indeed take the image of that small kernel intersected with a subgroup
surjecting to $B$. Sorted exponents of a subquotient are bounded
termwise by those of the original group, padding by zeros. This follows
for quotients by counting generators of successive $p$-power multiples,
and for subgroups by duality. The coinvariant inequality of e025 Wild,
Corollary 6.2 (used as an input for finite $p$-groups acting on free
$\mathbf Z_p$-lattices), gives
\[
 F_B(h)\le F_{B'}(0)\le F_{\operatorname{tors}X_P}(0)
 \le \operatorname{rank}X-\operatorname{rank}X^P .
\]
The invariant rank is unchanged on removing torsion since multiplication by
its exponent lifts fixed vectors. This proves the bounds.

\subsection{One module and all the virtually abelian covers}
For $m=p^a>1$, $d\ge3$, put $T=\mathbf Z_p^d$, $V=T/mT$, and let $v_j$
be the images of the standard generators. Write $N_V=\sum_{v\in V}v$.
In group rings we write the action multiplicatively. Put
\begin{align*}
 P&=\mathbf Z_p[V]^d,\quad J_V=\mathbf Z_p[V]/\mathbf Z_p N_V,\\
 j &: J_V\to P,\quad z\mapsto ((v_i-1)z)_{i=1}^d,\qquad
 L=P/j(J_V).
\end{align*}
The map is injective and split over $\mathbf Z_p$ since its reduction
modulo $p$ is injective (the joint invariants are the constant vectors).
This gives the dual syzygy of c3ed after changing each basis by a signed unit.
The rank of $L$ is $(d-1)m^d+1$.
Write $x_i$ for the image of the $i$th identity basis vector, and
$\alpha_i:L\to\mathbf Z_p$ for coordinate augmentation.
For each $W\le V$, the connecting map identifies
\[
 H_1(W,L)\simeq\operatorname{tors}((J_V)_W)=\mathbf Z/|W| .
\]
Indeed $P$ is free over $W$ and rational coinvariants are exact.
In coinvariants the generator is the sum of the cosets of $W$, so
inclusion into $V$ multiplies by $[V:W]$. The full generator is represented
by $\sum_i[v_i]\otimes x_i$, with boundary convention
$\partial([v]\otimes x)=(v-1)x$.

For a finitely generated abelian pro-$p$ module $Y$ acted on via $V$,
the argument of c3ed, Theorem 3.1, gives
\begin{equation}\label{hquot}
 C(Y\rtimes T)^\vee \simeq H_1(V,Y)/
 \sum_{d(W)\le2}\operatorname{im}H_1(W,Y).
\end{equation}
Here $d(W)$ is the number of generators. To include mixed torsion and
free modules directly, split a CP extension on $Y$ and $T$
using the finite quotient in Lemma~\ref{arith:cp}. The cross term
$a_t(y)$ in the product of $(x,t)$ and $(y,s)$ satisfies
$a_{t+s}(x)=a_s(x)+a_t(sx)$ and vanishes for $t$ acting trivially.
Preserving commuting pairs means $a_t(y)-a_s(x)=0$ when
$(t-1)y-(s-1)x=0$. The functional thus factors through that difference
and extends continuously to $Y$ by finite approximation and divisibility.
This gives one coboundary for the pair of generators, equivalently for
their subgroup. Conversely those coboundaries imply preservation.
Dualizing the bar chains gives \eqref{hquot}. In particular
\[
 \mathcal D(L\rtimes T)\simeq\mathbf Z/M,\qquad M=m^{d-2}.
\]

Choose the subgroup $W$ spanned by $v_1,v_2$, and a quotient $Q$ of
$V/W$ of any order $q\mid M$, including $q=1$. Write $k=M/q$.
Define
\[
 X=\mathbf Z_p[Q]/\mathbf Z_p kN_Q,\quad
 f:J_V\twoheadrightarrow X,\qquad
 L'=(P\oplus X)/\{(jz,-f z):z\in J_V\}.
\]
The group quotient induces $f$ since $N_V$ goes to $m^2kN_Q$.
The exact sequence $0\to X\to L'\to L\to0$ gives a cover, with
$\operatorname{rank}X=q-1$, rational invariant rank zero, and torsion
order $k$. Since $f$ is onto, $P\to L'$ is onto. We claim
\begin{equation}\label{vanishX}
 \mathcal D(L'\rtimes T)=0.
\end{equation}
First, $H_1(V,X)$ comes from $H_1(V,\mathbf Z_p[Q])$, because
the map on coinvariants of the relation is multiplication by $kq$,
injective on $\mathbf Z_p$. A permutation module has its first
homology generated by stabilizer loops, hence by cyclic images. Indeed
a cycle is a balanced sum of directed edges on each orbit, and inserting
paths to a base point reduces each edge to a stabilizer loop modulo
bar boundaries, with the extra paths cancelling in the sum.

The connecting map $H_1(V,L)\to X_V$ is reduction
$\mathbf Z/|V|\to\mathbf Z/M$. Its kernel comes from $H_1(W,L)$.
Every such $W$-class lifts to $H_1(W,L')$ since the sum of representatives
of $V/W$ maps to $kN_Q=0$ in $X_W=X$. Subtract these lifts from a class
of $H_1(V,L')$. The remainder comes from $H_1(V,X)$, already handled
by cyclic images. This proves \eqref{vanishX}. Both the relation $kN_Q$
and the choice of $W$ matter for vanishing upstairs.

For Theorem~\ref{cost} take $d=3$, the common $T=\mathbf Z_p^3$, and
$Y=\bigoplus_i L_i$ for $m_i=p^{b_i}$. Put $G=Y\rtimes T$.
For each minimizing tuple use $q_i=p^{c_i}$ and replace $L_i$ by $L_i'$.
The cross-term argument separates on direct sums even if the actions have
different kernels. Indeed one can test the commuting-pair implication
on one summand at a time, and add the resulting identities.
This proves all assertions for virtually abelian covers.
For $q_i=1$ this gives a finite central extension of degree $|B|$.
No smaller finite kernel, even nonabelian, can satisfy (Z), by transgression.

\subsection{Central lattice extensions and an obstruction in higher rank}
For a single summand and arbitrary $d\ge3$, write $t_i$ for the coordinates
of $t\in T$ and $e_i$ for the basis of $T$. Consider
\[
 E_*=(L\oplus\mathbf Z_p)\rtimes T,\qquad
 t(y,z)=(\bar t y,z+t_1\alpha_1(y)).
\]
This is an action since $\alpha_1$ is invariant. The added direction is
central. The action of $me_1$ on $(x_1,0)$ shows that the cover is
not virtually abelian, since taking any positive powers preserves a
nontrivial commutator.

\begin{theorem}\label{central}
For $G_m=L\rtimes T$ as above,
\[
 \mathcal D(E_*)\ \simeq\ \mathbf Z/m^{d-3}.
\]
The map to $\mathcal D(G_m)=\mathbf Z/m^{d-2}$ is injective.
For every central extension of $G_m$ by a finite-rank free
$\mathbf Z_p$-module, the image of its Artin kernel contains
$m\mathcal D(G_m)$. Thus no central lattice extension of any rank
can satisfy (Z) when $d\ge4$.
\end{theorem}
\begin{proof}
The bilinear cross term $K(t,y)=t_1\alpha_1(y)$ reduced modulo $m$
and divided by $m$ gives a class in $C(G_m)$. Indeed it factors through
$V$ in the first variable and evaluates to $1/m$ on the full generator.
All bicyclic images in $H_1(V,L)$ are multiples of $M$, divisible by $m$.
The kernel of inflation to $E_*$ on $C(G_m)$ consists of classes
$\beta K$ with $\beta:\mathbf Z_p\to\Delta$ a continuous character,
subject to preservation. Evaluation on the commuting pair $me_1,x_1$
requires $\beta(m)=0$. The preceding observation proves sufficiency,
so the kernel has order $m$.

We prove surjectivity of inflation on CP classes, since the extension
itself fails to preserve some commuting pairs. Split a CP class of $E_*$
on its two abelian factors. Its cross term vanishes on the extra central
coordinate, so takes the form $a_t(y)$. For $t\in mT$, one has
$a_t(y)=0$ whenever $t_1\alpha_1(y)=0$. By additivity on $mT$ and
in $y$, its restriction there equals $\beta K$ for a character $\beta$
of $\mathbf Z_p$, choosing $\beta(m)=a_{me_1}(x_1)$ by divisibility.
Subtract $\beta K$, a coboundary upstairs obtained from the last coordinate.
The remaining term factors through $V$ and vanishes on pairs satisfying
\[
 (v-1)y=(w-1)x,\qquad t_1\alpha_1(y)=s_1\alpha_1(x),
 \qquad v=\bar t,\quad w=\bar s.
\]

If $z$ is fixed by $v$ and $\alpha_1(z)\in m\mathbf Z_p$, the adjusted
term $a_t(z)$ vanishes. Indeed use $s=me_1$ and choose $x$ with
$\alpha_1(x)=t_1\alpha_1(z)/m$. Both equations hold, and $a_s(x)=0$.

Every two-generator subgroup of $V$ is contained in a rank-two direct
summand by elementary divisors. Fix a basis $v,w$ of such a summand.
Every one-cycle there has a representative $[v]\otimes y-[w]\otimes x$
by the bar relation. Applying $\alpha_1$ on coefficients maps this cycle
to $v\alpha_1(y)-w\alpha_1(x)$ in $V$. Its class is zero since the
original cycle maps into $M H_1(V,L)$ and $m\mid M$. By independence
of $v,w$ both augmentations are divisible by $m$. Subtract from $y$
a multiple of $\sum_{j=0}^{m-1}v^j x_1$ to make $\alpha_1(y)=0$,
and do the same for $x$ with $w$. The preceding observation shows
that evaluation has not changed. The adjusted pair satisfies both
equations, so evaluation vanishes. This proves descent to $C(G_m)$,
and proves the first two claims.

For optimality take any central extension by a lattice $N$, and any
$\beta:N\to\Delta$ whose transgression lies in $C(G_m)$. In the
preimage of $L$, choose ordered products of powers of lifts of a basis
as section. The group law has a bilinear correction $b(x,y)\in N$
by commuting the lifts (pass from integers to $\mathbf Z_p$ by continuity).
Write $B_0(x,y)=b(x,y)-b(y,x)$. The character $\beta$ kills all
these commutators. Pass to coordinates with second coordinate decreased
by $b(x,x)/2$ in $N\otimes\mathbf Q_p$. The law then has correction
$B_0(x,y)/2$. In these coordinates conjugation by a lift of $t$ takes
the form
\[
 (y,z)\longmapsto(\bar t y,z+f_t(y)).
\]
Here the map on the rational central pushout is well defined by centrality.
The alternating form is invariant by conjugation, so $f_t$ is additive
and $f_{t+s}(y)=f_s(y)+f_t(\bar s y)$. Conjugations compose exactly
since changes of lift are central. These functions are continuous by
taking lifts of the basis of $T$ and ordered powers.

The map $f_{mt}$ is invariant on $L$ by commutativity of the action,
and additive in $t$. Thus $f_t-f_{mt}/m$ factors through $V$ and is
a rational coboundary, by averaging the cocycle identity. In particular
\[
 m\sum_i f_{e_i}(x_i)=\sum_i f_{me_i}(x_i).
\]
The right side is a sum of commutators above commuting pairs, so lies
in $N$ and is killed by $\beta$. On the other hand, take the product
$R$ of the commutators $[\widetilde e_i,\widetilde x_i]$, using
$[g,h]=ghg^{-1}h^{-1}$. It lies in $N$ since
$\sum_i(v_i-1)x_i=0$. The law above shows that $R-\sum_i f_{e_i}(x_i)$
is a sum of half-values of $B_0$ on integral vectors. Multiplication
by $m$ puts these in $\ker\beta$, also at two because $2\mid m$
there. Finally the evaluation of the transgressed class on the full
cycle is $\pm\beta(R)$ since after pushout the preimages of $T$ and $L$
split as abelian extensions, and the commutators multiply to the sum
of their cross terms. Consequently $m\beta(R)=0$. By transgression
this bounds the entire inflation kernel by $m$-torsion. Duality proves
the claim.
\end{proof}

\subsection{The same base tower}
For $d=3$ take the direct sum of the $L_i\oplus\mathbf Z_p$ with the
actions just constructed. The cross-term argument still separates over
summands, since both factors of the semidirect product are abelian.
Theorem~\ref{central} gives the central assertion of Theorem~\ref{cost}.

Over $\mathbf Q(i)$ the maximal pro-$p$ group unramified outside $p$
is free on two generators, as in c3ed, Theorem 9.1. The precise input
is Gras--Jaulent, \href{https://arxiv.org/abs/0805.1168}{0805.1168v1},
Theorem and Definition 0(iv) to (i). An element satisfying the local
$p$-power conditions and the other valuation conditions generates
a $p$th power ideal. Gaussian principal ideal theory thus reduces the
test to units. For odd $p$ all units are $p$th powers and the unramified
completions over $p$ have no $p$th roots of unity of order $p$.
At two the one generator $i$ modulo squares stays nonsquare at the
unique dyadic place since $\Phi_8(1+X)$ is Eisenstein. Both root ranks
then equal one. There is one complex place and no real place.

Choose generators $\sigma,\tau$ of this free group with cyclotomic
coordinates $1,0$, by swapping, unit powering and multiplication.
Over the indicated layer the subgroup of index $D=p^u$ has the
generators $\sigma^D,\sigma^j\tau\sigma^{-j}$ for $0\le j<D$
by word rewriting and closure. They can be sent to any prescribed
generators of a pro-$p$ group by mapping the original two generators
to a cyclic wreath product and projecting this subgroup to coordinate
zero, as in c3ed, Section 9. Explicitly send $\sigma$ to a cyclic shift
with first coordinate the desired first generator, and $\tau$ to a tuple
of the other images ordered so their shifts bring them to coordinate zero,
correcting by conjugation by the first generator where it occurs.
Choose for $G$ the first basis element of $T$, its other two basis
elements, and the $3s$ vectors $x_j$ from all summands, padding by
identities. The first coordinate of $T$ gives exactly the cyclotomic map
after renormalizing by $D$.

For every cover above, lift these same generators using the displayed
presentations. For $L'$ they generate by the surjection from $P$.
For $E_*$ the product of commutators on the full cycle in each summand
is exactly the corresponding central generator, by the formula for $K$.
Thus the lifts generate as well. Their projections give the original
epimorphism on the fixed set of subgroup generators. This proves simultaneous
realization over the same tower, finishing Theorem~\ref{cost}.

\subsection{The localization in Part II}
For every epimorphism $\nu:G\to\mathbf Z_p$ and torsion-free compact
$p$-adic Lie pro-$p$ group $G$, the common kernel of the relative
boundary and all $\rho\otimes\nu$ determinants on the canonical
$K_1(\Lambda_{S^*})$ is naturally $\mathcal D(G)$. Here the notation
and evaluation maps are those of the author's Part II, Corollary II.2.3,
v3, retaining the definition of the tests without imposing its vanishing
hypothesis. Relative exactness gives an integral lift. Evaluation at
the trivial character gives the ordinary tests. Conversely every finite
character of the direction gives a finite-image twist, and characters
separate the finite quotient algebras, so all the integral determinant
series of an element of $\mathcal D(G)$ are one. The integral map is
injective by Witte, \href{https://arxiv.org/abs/1109.3423}{1109.3423v2},
Corollary 3.9, with complete DVR $\mathbf Z_p$, no $p$-torsion and
a splitting by powers of a lift of $1$. This is a direct consequence of
those inputs. It makes the two torsion-free minima above statements about
the canonical localization. No assertion of injectivity into the classical
quotient is involved.

\subsection{Arbitrarily large optimal finite kernels above one fixed tower}
There is a useful distinction between restricting ramification and
fixing a particular larger extension in which to solve the problem.

\begin{theorem}[Prescribing the full optimal type]\label{forced}
Fix the same $G$ of Theorem~\ref{cost} with the same
$B=\bigoplus_{i=1}^s\mathbf Z/p^{b_i}$. For any integers $k_i\ge0$
there is a torsion-free metabelian virtually abelian source
$\Gamma\twoheadrightarrow G$ for which
\[
 A_{\min}\simeq\bigoplus_{i=1}^s\mathbf Z/p^{b_i+k_i},\qquad
 \ker(\Gamma^{\rm ab}\to G^{\rm ab})\simeq
 \bigoplus_{i=1}^s\mathbf Z/p^{k_i}.
\]
In particular the bound of Corollary~\ref{arith:fixed} is sharp in
every elementary divisor in this construction. The optimal intermediate
extension is unique as an intermediate field. The same lower Galois
tower works for all tuples if $p^u\ge4s+2$, with no new ramified
finite places outside $p$. Thus the minimum degree under a prescribed
source can be unbounded even for fixed field, fixed lower tower,
fixed allowed ramification and a uniform bound on the number of
topological generators of the sources.
\end{theorem}
\begin{proof}
First take one summand $m=p^b$, $d=3$, $q=mp^k$. Let $T$ act on
$Q=C_q$ by the first coordinate, and let $X=\mathbf Z_p[Q]/\mathbf Z_pN_Q$.
The $T$-map $f:J_V\to X$ first projects to $J_{C_m}$ by the first
coordinate and then sends a basis vector to the sum of all its lifts
in $Q$. This is well defined, since the latter map sends a norm to a
norm. On coinvariants it sends $1\bmod m^3$ to $p^k\bmod q$.
Form the pushout
\[
 Y=(P\oplus X)/\{(jz,-f z):z\in J_V\},\qquad
 \Gamma=Y\rtimes T .
\]
The sequence $0\to X\to Y\to L\to0$ has free ends, hence $Y$ is a
lattice. Its action is finite, possibly through a larger group than $V$.
The kernel of the map on abelianizations is the cokernel of
$(J_V)_T\to X_T$, hence is cyclic of order $p^k$.

The largest intermediate central extension has kernel $X_T=\mathbf Z/q$.
For a commuting pair of $G_m$, choose lifts of its lattice coordinates
in $P$. The commutator defect in $X_T$ is obtained by applying $f$
on coinvariants to the corresponding two-term cycle under the connecting
map to $(J_V)_V$. Indeed both orders differ by
$(v-1)\widetilde y-(w-1)\widetilde x$, an element of $j(J_V)$.
As the cycle comes from a bicyclic subgroup, its connecting class
is a multiple of $m$. The defect is therefore zero. This extension
is CP. Its transgression has image in $C(G_m)$ and has order $m$,
since the product of commutators on the full cycle is $p^k\bmod q$.
Equivalently, the kernel on characters is dual to the cokernel on
coinvariants just computed. Thus transgression is onto $C(G_m)$.

Take the direct sum of these pushouts with common $T$. All arguments
separate by summands, so with $N=\ker(\Gamma\to G)$ one obtains
$A=N/\overline{[\Gamma,N]}=\bigoplus_i\mathbf Z/p^{b_i+k_i}$.
The map $A^\vee\to C(G)$ is onto with kernel contained in $pA^\vee$. In coordinate $i$ the restriction to the full cycle is evaluation on
$p^{k_i}$, so a kernel character is a $p^{b_i}$-multiple.
For any qualifying intermediate extension the invariant characters of
its kernel pull back to a subgroup of $A^\vee$ surjecting on $C(G)$.
It must be all of $A^\vee$, by reduction modulo $p$. Thus the subgroup
of $N$ removed in this intermediate extension lies in
$\overline{[\Gamma,N]}$. The largest central extension itself qualifies
and has zero Artin kernel by Lemma~\ref{arith:cp}. This proves both
minimality and uniqueness in the full lattice of intermediate extensions.

Finally use the wreath construction above with the initial $3s+3$
generators lifted through $P$, and one extra generator for each $X$,
projecting to identity in $G$. Reserve those same identity slots in
the original epimorphism independently of the tuple. This realizes
every source above that one lower tower. If instead all extensions
of the base are allowed, the degree $|B|$ is already attained by
Theorem~\ref{cost}. The examples do not force extra degree in the
absolute problem of Theorem~\ref{arith:local}.
\end{proof}

\section{Scope and dependencies}
A comparison with \href{https://hexagonmath.org/2612.10245v3}{2612.10245v3},
Part II, distinguishes the determinant domain from the classical fraction
algebra. Theorems II.1.1 and II.2.1 treat open centre or restricted
derived groups. The nontrivial examples above have a higher-rank
derived lattice. Theorem II.1.2 concerns the action bound on the
classical ambiguity and the prime-to-$p$ calculation. Our conclusions
apply to the kernel on the order. Its image under classical localization
may be smaller.

The absolute quotient argument in OpenAI,
\href{https://github.com/openai/math/blob/main/preprints/The-arithmetic-tensor-curve-December-30-2026/XV/paper.tex\#L4585-L4598}{The arithmetic tensor curve, XV, Lemma 12.4},
allows arbitrary larger finite quotients. For finite $p$-group targets its
vanishing transition also follows from Theorem~\ref{arith:optimal}
and Corollary~\ref{arith:absolute}. Our optimization fixes the source,
measures each elementary divisor, and also treats infinite targets with
finite integral defect. Neither argument addresses the full classical
quotient of our infinite group. No absolute orientation or arithmetic
existence theorem enters the proof.

The remaining internal inputs are the finite group identification and
continuity in the proof of c3ed, \emph{Exact wild kernels of equivariant
Iwasawa determinants}, Theorem 3.1, and the inequality in e025,
\emph{Wild ambiguity of equivariant Iwasawa determinants}, Corollary 6.2.
The latter is used only in the virtually abelian lower bound. Our
construction and central obstruction have been given directly.
The needed results are cited individually; the abstract optimal-cover theorem is independent of the e025 lattice inequality. The arithmetic statements auxiliary to the group-theoretic
ones use the sources specified where they enter. Priority remains open.

Related precedents include the lifting and reduction indices of a
cyclic central embedding problem in H.~Opolka, \emph{The Schur Multiplier and Central Embedding Problems},
Remark (2.2) and Proposition (2.3), and K.~Miyake and N.~Ormerod,
\emph{Abundant central extensions of non-trivial genera}, Theorems 2
and 4, on genus contributions for extensions realizing the full Schur
multiplier. A bound by roots of unity for one local extension and the
possibility of extra degree are established themes. The simultaneous
filtration of the commuting-pair subgroup, optimization with a prescribed
source and the dimension bounds above are the relevant comparisons.

AI tools used: ChatGPT
\end{document}